\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\N}{\mathbb N}
\title{Complementary equations with advanced subscripts:\\
a corrected classification and Conjectures 18 and 19}
\author{Daniel Cahill}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We derive a unique explicit recursive description of the increasing
complementary positive-integer sequences satisfying
$a_n=b_{pn}+b_{qn}$, $b_0=1$, for every $1\le p<q$.
It yields a corrected form of Kimberling and Moses's Conjecture 6,
including the exact minimal translation and gap periods, and resolves
their Conjectures 18 and 19: the specified index gaps are exactly
$1,2,3,4,5$, and the selected index set has natural density $2/5$.
The printed cutoff 111 is also justified in the convention of their
Program 7.4. The statements and proofs are accompanied by an end-to-end
Lean 4 formalization.
\end{abstract}
\section{Introduction and conventions}
Kimberling and Moses \cite{KM} investigate complementary equations with
advanced subscripts. Their Theorem 1 establishes existence and uniqueness
in a broader model, Theorem 3 gives the case $(p,q)=(2,4)$, and
Theorem 17 establishes the offset bounds for $(p,q)=(1,2)$.
Bogdanov's earlier MathOverflow proofs \cite{Bog1,Bog2} also give
the latter bounds and the $(2,4)$ formula. The case $(1,2)$ is
recorded in OEIS A304799 and A304800. We reprove the needed
structure directly, not claiming priority for those known facts.
Our contributions are the uniform explicit recursive block description,
the corrected general classification in Conjecture 6, and the complete
gap and density conclusions in Conjectures 18 and 19.
All indices start at zero. A complementary pair consists of strictly
increasing sequences of positive integers with disjoint ranges whose
union is all positive integers. A solution for $(p,q)$ is such a pair
with $b_0=1$ and
\begin{equation}\label{eq:orig} a_n=b_{pn}+b_{qn}\quad(n\ge0).\end{equation}
We distinguish the corrected result for Conjecture 6 from the printed
form, which has two incorrect moduli in general. The already printed
example $(h,k)=(3,2)$ itself displays the mismatch; the contribution
here is the complete classification and sharp periods for all
parameters, not that elementary observation alone.
\section{Classification of complementary solutions}
Let $H=p+q\ge3$, $s=H+1$. For any $d:\N\to\{2,3\}$ define
\begin{equation}\label{eq:form}
 a_n=sn+d(n),\qquad
 b_{Ht+r}=st+r+1+\mathbf1_{r+1\ge d(t)}
 \quad(0\le r<H).
\end{equation}
Each block $\{st+1,\ldots,s(t+1)\}$ contains exactly one $a$-value,
and the remaining $H$ integers are precisely the corresponding $b$-values.
Consequently both sequences increase, their positive ranges partition
the integers, and $b_0=1$.
\begin{theorem}\label{th:general}
For every $1\le p<q$, there is a unique solution to \eqref{eq:orig}.
It is given by \eqref{eq:form}, with $d(0)=2$ and the recurrence
\begin{equation}\label{eq:rec}
 d(n)=
 \begin{cases}
 2,&r=0,\\
 5-d(\lfloor pn/H\rfloor),&r=1,\\
 5-d(\lfloor qn/H\rfloor),&r=H-1,\\
 3,&2\le r\le H-2,
 \end{cases}
 \qquad r=pn\bmod H .
\end{equation}
\end{theorem}
\begin{proof}
Both recursive arguments, whenever invoked, are smaller than $n$.
Thus \eqref{eq:rec} defines a binary-valued offset in $\{2,3\}$.
Write $pn=Hu+r$ and $qn=Hv+w$, $0\le r,w<H$.
When $r=0$, $w=0$ and $u+v=n$, so the sum of the two $b$ values
equals $sn+2$. Otherwise $w=H-r$ and $u+v=n-1$.
For $2\le r,w\le H-2$ both skip indicators in \eqref{eq:form}
are one, giving $s(n-1)+H+4=sn+3$.
For $r=1$, the first block contribution is $5-d(u)$ and the
second is $H+1$; their total including the block bases is
$sn+5-d(u)$. The case $w=1$ is symmetric. These are precisely
the four branches of \eqref{eq:rec}. Thus the constructed pair
satisfies \eqref{eq:orig}.

For uniqueness, induct on the common prefix of $a$. Since
$a_n=b_{pn}+b_{qn}>b_{qn}$, the first $qn+1$ values of $b$ are
exactly the first $qn+1$ positive integers outside
$\{a_0,\ldots,a_{n-1}\}$. No later $a$-value can occur among them,
by strict increase. The known prefix therefore fixes $b_{pn},b_{qn}$
and hence $a_n$. Induction fixes all of $a$; complementarity and
increase then fix $b$.
\end{proof}
\section{Conjecture 6: exact periods and corrected formulas}
In the notation of \cite[Conjecture 6, p.~8]{KM}, take $h,k\ge2$,
$p=h$, $q=kh$, $L=k+1$, $H=hL$, $s=H+1$, $P=sL$ and $T=HL$.
The remainder $hn\bmod H$ is always a multiple of $h$.
The exceptional remainder branches $1,H-1$ cannot occur.
Hence Theorem~\ref{th:general} gives
\begin{equation}\label{eq:d6}
 d(n)=2+\mathbf1_{L\nmid n}.
\end{equation}
In particular the initial values are $a_0=2$, $a_i=si+3$ for
$1\le i\le k$, and the additional initial value $a_L=sL+2$.
\begin{theorem}\label{th:c6}
For every pair $h,k\ge2$ and every solution in the original model:
\begin{enumerate}
\item The $a$ sequence satisfies
\[
 a_{n+L+1}+a_n=a_{n+L}+a_{n+1}\quad(n\ge0).
\]
Its range is exactly the positive integers in the $L$ residue classes
$a_0,\ldots,a_{L-1}$ modulo $P$. The least positive translation
preserving this range is $P$.
\item The $b$ sequence satisfies
\[
 b_{n+T+1}+b_n=b_{n+T}+b_{n+1}\quad(n\ge0),
\]
and its successive-difference sequence has least positive period $T$.
\item The printed $a$ modulus $P_0=(k+1)(2k+h+1)$ works exactly for
$h=2$. For $h\ge3$ it fails. The printed $b$ recurrence parameter
$m=(k+2)hk+h-5=T-5$ fails for every $h,k\ge2$.
\end{enumerate}
\end{theorem}
\begin{proof}
Equation \eqref{eq:d6} has period $L$. Consequently
$a_{n+L}=a_n+P$ and $b_{n+T}=b_n+P$, proving the corrected
recurrences. The first $L$ values of $a$ lie strictly between
$0$ and $P$; their repeated translates give exactly the asserted
residue classes.

Suppose $m>0$ preserves the $a$ range under positive translation.
Then $a_i=2+m$ and $a_j=s+3+m$ for some $i<j$. Their difference
$s+1$ forces $j=i+1$, since any two-step gap is at least $2s-1$.
It also forces $d(i)=2$, $d(i+1)=3$, hence $L\mid i$ and
$m=si$ is divisible by $P$. This proves minimality.
When $h=2$, $P_0=P$; when $h\ge3$, $0<P_0<P$, so the
printed residue law would contradict minimality.

Let $g_j=b_{j+1}-b_j$. Within a block in \eqref{eq:form} the
unique gap of size two crosses the missing $a$-value, and gaps
between blocks have size one. Thus
\[
 g_j=2\iff j=Ht+\mathbf1_{L\nmid t}\quad(t\ge0).
\]
All other gaps equal one. The distance from the $2$-gap at index
$0$ to the next is $H+1$. The ordered distances between consecutive
$2$-gaps repeat $H+1$, then $L-2$ copies of $H$, then $H-1$.
The only starts of a distance $H+1$ are indices $Tt$.
If $m>0$ is a period of $g$, the first such pattern translates to
$m$, forcing $T\mid m$. Since $T$ is already a period, it is least.

Finally the printed recurrence with parameter $m=T-5$ requires
$b_j+b_{j-m-1}=b_{j-1}+b_{j-m}$ for $j\ge m+1$.
Taking $j=T+1$ compares $g_T=2$ and $g_5=1$ (because $H\ge6$).
This contradicts the recurrence in its stated range for every pair.
\end{proof}
\section{Conjecture 18: the entire gap set and the cutoff}
For $p=1,q=2$ let $E(n)=d(n)-2\in\{0,1\}$.
Equation \eqref{eq:rec} becomes
\begin{equation}\label{eq:bit}
 E(3u)=0,\quad E(3u+1)=1-E(u),\quad
 E(3u+2)=1-E(2u+1).
\end{equation}
The selection condition in the original conjecture is
$b_{3i+1}=4i+2$, since $b_{3i+1}=4i+3-E(i)$.
Thus write $S=\{i\ge0:E(i)=1\}$.
The source writes $s_i=b_{3i+1}$. Its displayed selected-index
list uses one-based positions (the members of $S+1$), which
does not change successive gaps or the density.
\begin{theorem}\label{th:gaps}
The differences between consecutive members of $S$ are exactly
$\{1,2,3,4,5\}$. All five first occur in the prefix through index 73.
In the truncation convention of Program 7.4 of \cite[p.~19]{KM},
the least outer loop cutoff containing all five is 111.
\end{theorem}
\begin{proof}
The recurrence gives $E(9u+1)=1$ and $E(9u+5)=1$.
These forced members alternate with distances 4 and 5, so every
interval of five consecutive nonnegative integers contains a
member of $S$. No consecutive selected indices differ by more than
five. The following exact evaluations of \eqref{eq:bit} establish
each possible positive gap, with all intermediate indices unselected:
\begin{center}
\begin{tabular}{ccl}
\toprule
Gap & Consecutive indices & $E$ on the closed interval\\
\midrule
1 & $13,14$ & $11$\\
2 & $5,7$ & $101$\\
3 & $7,10$ & $1001$\\
4 & $1,5$ & $10001$\\
5 & $68,73$ & $100001$\\
\bottomrule
\end{tabular}
\end{center}
The exact selected indices through 73 are
\[
\begin{gathered}
1,5,7,10,13,14,17,19,23,25,28,32,34,37,41,44,46,47,\\
49,50,53,55,59,61,64,65,67,68,73.
\end{gathered}
\]
This list follows by induction from \eqref{eq:bit}; no
five-gap ends before 73. The source program's outer cutoff $z$
forms $2z+1$ terms of the $b$ sequence, and processes selected
indices no larger than $\lfloor(2z+1)/3\rfloor-1$.
This is at least 73 exactly when $z\ge111$.
The source's cutoff is therefore correct in its own convention.
\end{proof}
\section{Conjecture 19: exact natural density}
\begin{theorem}\label{th:density}
For the same original selection condition,
\[
 \lim_{N\to\infty}
 \frac{\#\{0\le i<N:b_{3i+1}=4i+2\}}{N}=\frac25 .
\]
\end{theorem}
\begin{proof}
Define periodic binary approximants $F_d$ and unresolved masks
$U_d$, initially $F_0(n)=0$, $U_0(n)=1$. Set
\[
\begin{array}{lll}
F_{d+1}(3u)=0,&F_{d+1}(3u+1)=1-F_d(u),&
F_{d+1}(3u+2)=1-F_d(2u+1),\\
U_{d+1}(3u)=0,&U_{d+1}(3u+1)=U_d(u),&
U_{d+1}(3u+2)=U_d(2u+1).
\end{array}
\]
All values remain binary. Induction shows both sequences have
period $3^d$ and $F_d(n)=E(n)$ whenever $U_d(n)=0$:
the zero branch is resolved immediately, and each other branch
reduces to the prior mask. This last assertion does not presume
the desired density or a statistical independence assumption.

Let $X_d=\sum_{n<3^d}F_d(n)$ and $Y_d=\sum_{n<3^d}U_d(n)$.
Multiplication by 2 and translation by 1 permute residues
modulo $3^d$, so summing the three branches gives
\[
 X_{d+1}=2(3^d-X_d),\qquad Y_{d+1}=2Y_d.
\]
From $X_0=0$, $Y_0=1$, it follows that
\[
 |5X_d-2\cdot3^d|=2\cdot2^d,\qquad Y_d=2^d.
\]
For $N=Q3^d+R$, $0\le R<3^d$, the first $N$ terms contain
$Q$ full periods and a tail. The mask bounds the discrepancy
between $F_d$ and $E$ by $Q2^d+R$, and the count of $F_d$
differs from $QX_d$ by a number $r'$ with $0\le r'\le R$.
Since $|5r'-2R|\le3R$, the mask and period estimates applied to
$C_N=\sum_{n<N}E(n)$ give
\[
 |5C_N-2N|\le 7Q2^d+10R.
\]
After division by $5N$ we may use the convenient bound
\[
 \left|\frac{C_N}{N}-\frac25\right|
 \le 2(2/3)^d+\frac{2\cdot3^d}{N}\quad(N>0).
\]
Given any positive tolerance, first take $d$ large enough
to make the first term smaller than half that tolerance;
then take $N$ large enough for the second. This proves the
asserted ordinary natural-density limit without restricting $N$
to powers of three. The original selection equivalence
transfers this result from $E$ to the complementary pair.
\end{proof}
\section{Formal verification and reproduction}
The accompanying Lean 4.19.0 project uses the pinned Mathlib \cite{Lean}
revision recorded in \texttt{replay.sh}. All ten source modules
were built from clean source at kernel trust level zero using
the cached pinned library dependencies. A separate fresh import,
\texttt{Audit.lean}, restates the exact original complementary
model, both corrected formulas, the printed $b$ refutation, and
the conjunction of the original gap and density statements.
The final printed axiom reports contain only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.
No additional axioms or unproved placeholders occur.
\begin{center}
\begin{tabular}{ll}
\toprule
Mathematical result & Lean declaration\\
\midrule
Existence and uniqueness & \texttt{general\_classification}\\
C6 exact formulas & \texttt{literal\_C6}\\
C6 least translation period & \texttt{A\_period\_minimal}\\
C6 least gap period & \texttt{BGap\_minimal}\\
C6 wrong modulus $h\ge3$ & \texttt{C6\_printed\_modulus\_refuted}\\
C6 modulus $h=2$ & \texttt{printed\_modulus\_h2}\\
C6 printed recurrence fails & \texttt{literal\_printed\_b\_refutation}\\
C18 least program cutoff & \texttt{first\_printed\_cutoff}\\
C18 and C19 exact statements & \texttt{literal\_C18\_C19}\\
\bottomrule
\end{tabular}
\end{center}
The included Python script is a separate exact-integer diagnostic,
not a substitute for the proofs of the universal statements.
The formal scope is exactly the results stated above, not an
assertion about least arbitrary homogeneous linear recurrences
or a general density formula for every coprime pair $(p,q)$.
\paragraph{Disclosure.}
The derivations, formalization, and manuscript were developed
with AI assistance under the research direction of Daniel Cahill.
The source proofs and reproducible verification are provided for
independent evaluation. This manuscript does not claim journal
peer review or guaranteed priority, and has not been submitted
as part of its preparation.


\begin{thebibliography}{9}
\bibitem{KM}
C. Kimberling and P. J. C. Moses,
Complementary Equations with Advanced \mbox{Subscripts},
\emph{Journal of Integer Sequences} \textbf{24} (2021),
Article 21.3.3.
\url{https://cs.uwaterloo.ca/journals/JIS/VOL24/Kimberling/kimb23.pdf}.
\bibitem{Bog1}
I. Bogdanov, Answer to a question on complementary sequences,
MathOverflow, 23 September 2019, revised 26 September 2019.
\url{https://mathoverflow.net/a/342287}.
\bibitem{Bog2}
I. Bogdanov, Answer to a question on binary differences of
complementary sequences, MathOverflow, 1 October 2019.
\url{https://mathoverflow.net/a/342901}.
\bibitem{Lean}
The Lean Community, \emph{Mathlib}, pinned revision
\href{https://github.com/leanprover-community/mathlib4/tree/c44e0c8ee63ca166450922a373c7409c5d26b00b}{\texttt{c44e0c8}} (full pin in archive),
\url{https://github.com/leanprover-community/mathlib4}.
\end{thebibliography}
\end{document}